\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\cris}{\mathrm{cris}}

\newcommand{\Nm}{\operatorname{N}}

\title{Wild automorphisms and Chow motives of K3 surfaces}
\author{Christopher D. Long}
\date{1 January 2027}
\hypersetup{pdftitle={Wild automorphisms and Chow motives of K3 surfaces},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We give a local condition on a wild automorphism of a K3 surface that makes its rational Chow motive of abelian type. Applications include all nonordinary K3 surfaces with a genus-one fibration in characteristic two and all nonordinary K3 surfaces with an automorphism of order the characteristic in odd characteristic. The proof constructs a curve of negative canonical degree on a threefold quotient. Specialization of the generic orbit and a partial trace give the Chow correspondences. Over finite fields we prove rational Tate for pairs by the classical homomorphism theorem. With the higher Tate theorem for abelian varieties we obtain rational and generalized Tate for arbitrary mixed products of these surfaces and abelian varieties. We exhibit dependence requiring ten transcendental factors. For any K3 surface over a finite field of characteristic two, Li's classification and our geometric result reduce rational Tate for all powers to middle codimension on the fifth power.
\end{abstract}

\section{Results}\label{intro}

Let $k$ be an algebraically closed field of characteristic $p>0$. A K3 surface $X$ is \emph{nonordinary} if Frobenius on $H^2(X,\OO_X)$ is zero, equivalently its formal Brauer group has height at least two, including infinity \cite[Theorem~5.1]{gk}. We use rational Chow groups and motives unless specified. A motive is \emph{of abelian type} if it belongs to the rigid tensor subcategory generated by motives of smooth projective curves, closed under direct sums and summands. Equivalently one can use abelian varieties \cite[p.~1]{vial}. Write $t_2(X)$ for the summand of a K3 motive left after removing the point, fundamental class and divisor projectors. Use the inverse intersection matrix of a basis of divisors for the last projector. This is the surface decomposition of \cite[Propositions~7.2.1 and~7.2.3]{kmp} in the K3 case.

\begin{theorem}\label{main}
Let $X/k$ be a projective K3 surface. Each of the following hypotheses suffices.
\begin{enumerate}
\item $p=2$, $X$ is nonordinary and $\NS(X)$ contains a nonzero isotropic vector.
\item $p=2$ and $X$ is a smooth double plane $W^2+c_3W=f_6$ with cubic a union of three concurrent lines or containing a multiple line.
\item $p$ is odd and $X$ admits an automorphism of order $p$. For $p=3,5$ assume also that $X$ is nonordinary.
\item $X$ satisfies the valuation condition of Theorem~\ref{criterion}.
\end{enumerate}
Then $h(X)$ is of abelian type and finite-dimensional in the sense of Kimura. For the fixed supersingular curve $C$ of genus $g_C$ in Section~\ref{geom}, there is an abelian variety $B_X/k$ of dimension $g_C(22-\rho(X))$ and a Chow isomorphism
\begin{equation}\label{degreeone}
                   t_2(X)\otimes h^1(C)(1)\ \simeq\ h^1(B_X).
\end{equation}
\end{theorem}

In the first case isotropy is equivalent to the existence of a genus-one fibration. No section is required. The condition holds if $\rho(X)\ge5$ and in rank two it amounts to $|\det\NS(X)|$ being a square. In the second case the isotropy condition can fail. All surfaces in the theorem are necessarily nonordinary. Indeed if $X$ is ordinary, $t_2(X)$ has a crystalline slope zero \cite[Proposition~6.17]{lied}, and the left of \eqref{degreeone} then has a negative slope.

\begin{corollary}\label{zero}
For any product $Y=\prod_{i=1}^a X_i$ of surfaces in Theorem~\ref{main}, any extension $K/k$ and any $r\ge0$, $\CH_r(Y_K)$ is generated by inserting cycles from at most $2r+1$ factors, using fixed base points elsewhere. In particular
\begin{equation}\label{chzero}
       \CH_0(Y_K)\simeq\Q\oplus\bigoplus_{i=1}^a \CH_0(X_{i,K})^0 .
\end{equation}
Over algebraically closed $K$ the last isomorphism holds also integrally, with $\Z$ in place of $\Q$.
\end{corollary}

Theorem~\ref{main} and Corollary~\ref{zero} require no higher Tate or CM Hodge theorem. The same holds for rational Tate on the product of \emph{two} such surfaces over finite fields, by Proposition~\ref{twist}. For longer products we use a further input.

\begin{theorem}\label{finite}
Let $k_0$ be a finite field of characteristic $p$. Use the rational Tate theorem for abelian varieties over finite fields. Let $Y$ be any product of powers of K3 surfaces over $k_0$ satisfying Theorem~\ref{main} geometrically, together with any abelian variety. Over every finite extension of $k_0$ the following hold.
\begin{enumerate}
\item The rational cycle maps after coefficient extension in every codimension are onto the Tate classes, for every coefficient prime including rational crystalline cohomology.
\item Rational and numerical equivalence with rational coefficients agree. The order of the zeta pole at each integer $r$ in the codimension range is the dimension of $\CH^r(Y)$ over $\Q$.
\item $K_i(Y)\otimes\Q=0$ for $i>0$.
\item Generalized Tate holds in prime-to-characteristic \'etale cohomology. In degree $i$ the sum of Frobenius eigenspaces with eigenvalue divisible by $q^r$ as an algebraic integer is supported in codimension at least $r$, where $q$ is the size of the ground field.
\end{enumerate}
The same conclusions hold on including K3 factors that become of abelian type by any other construction.
\end{theorem}

The abelian input is Milne's theorem \cite[Theorem~3.1]{milne}, using the recent Hodge theorem for CM abelian varieties of OpenAI \cite[Theorem~1.1]{oai}. See also van Hoften and Sempliner \cite[Theorem~I and \S1.3]{hs} for a second treatment and its relation to that proof. The assertions about equivalences, poles and $K$-theory use Kahn \cite{kah}. These arithmetic conclusions are relative to the indicated results. The geometric construction proves an identity of Chow correspondences, which allows us to use Kahn's theorem.

\begin{theorem}\label{five}
Use the same abelian input and the necessary direction of Li's classification \cite[Theorem~11.4]{li}. For any K3 surface $X$ over a finite field of characteristic two the following are equivalent.
\begin{enumerate}
\item Geometric rational Tate holds on every $X^n$, in every codimension and at every prime.
\item Geometric rational Tate holds in codimension five on $X^5$ at one prime $\ell\ne 2$.
\end{enumerate}
\end{theorem}

Geometric Tate means that classes fixed by some power of Frobenius are spanned after scalar extension by cycles over finite extensions. Averaging gives the corresponding assertion over each field of definition. Section~\ref{example} gives two examples in Theorem~\ref{finite} with a ten-term relation that cannot be built from shorter relations. We do not claim that five is necessary in Theorem~\ref{five}. In Section~\ref{sec:degrees} we give the short list still requiring a cycle test. In each surviving case one projected self-intersection suffices by Proposition~\ref{one}.

\subsection{Relation to other work}

The square of a K3 surface over a finite field is covered by Ito, Ito and Koshikawa \cite[Theorem~1.5]{iik}. Multiplicative relations among Frobenius eigenvalues may require cycles on higher powers. Li \cite[Theorem~A]{li} gives a tenth-power test in all characteristics and a sixth-power test at odd finite height. His geometric reduction uses the integral lattice of relations. Proposition~\ref{twist} below covers two possibly different surfaces in Theorem~\ref{main} by the classical homomorphism theorem alone. Theorem~\ref{five} uses extra geometry in characteristic two to remove the cases requiring longer generators. For a reduction of mixed products to one comparison per surface with abelian factors see Pineda Montoya \cite[Theorem~3.2]{spm}.

The diagonal quotient in the Gaussian half twist over the complex numbers \cite[\S\S3--5]{half} provides a precedent for the use of noncanonical singularities to obtain a curve source. Our action is wild. The auxiliary curve may have genus greater than one. Its canonical divisor then contributes a positive term, which we remove by prescribing the contacts of a test curve. We need only a normal projective model of the threefold and control of a single divisorial valuation. A partial trace in Chow recovers the surface summand even when only some character pairs survive the diagonal quotient.

\section{A wild quotient}\label{geom}

Write $r=3$ when $p=2$ and $r=2$ when $p$ is odd. Let $C$ be the smooth projective curve with affine equation $w^p-w=s^r$, let $j$ send $w$ to $w+1$, and let $O$ be its unique point at infinity. Thus $C/j=\PP^1_s$. Put
\[
      2g_C=(p-1)(r-1), \qquad n=2g_C-2=(p-1)r-p-1.
\]
In characteristic two use the elliptic curve parameter $\tau=s/w$ and the differential $ds$. For odd $p$ use the hyperelliptic parameter $\tau=w^{(p-1)/2}/s$ and $dw/s$. The differential has divisor $nO$ and is invariant. Since $w$ has pole order $r$, the order of $j^*\tau/\tau-1$ is $r$ in both cases.

The curve is supersingular. In characteristic two its trace over $\F_2$ is zero. For odd $p$ the map $w\mapsto w^p-w$ on $\F_{p^2}$ has image the trace-zero line, and all nonzero elements of that line have the same quadratic character, as all $\F_p^\times$ are squares there. The count over $\F_{p^2}$ is $p^2+1\pm p(p-1)$. The Weil bound is attained at one end, so all Frobenius eigenvalues coincide over $\F_{p^2}$ and become $p^2$ over $\F_{p^4}$.

\begin{theorem}\label{criterion}
Let $g$ act with order $p$ on a projective K3 surface $X/k$. At a fixed point take regular parameters $u,v$ of coprime positive weights $a,b$ and use the monomial valuation $\nu$ in these parameters. Alternatively, for a pointwise fixed irreducible curve use its order of vanishing with weights $(a,b)=(0,1)$ and $v=0$ the equation of the curve near a general point. Set
\[
 d=\min\{\nu(g^*u-u)-a,\nu(g^*v-v)-b\},\qquad \nu(0)=+\infty .
\]
If
\begin{equation}\label{bound}
                                p d\ \ge\ r(a+b),
\end{equation}
then $X/g$ and $(X\times C)/(g,j)$ each contain a rational curve through the geometric generic point, and the conclusions of Theorem~\ref{main} hold for $X$.
\end{theorem}

One can use parameters in the local ring throughout. In either case the valuation of every difference $g^*z-z$ for $z\in k(X)^\times$ is at least $\nu(z)+d$. Indeed expand regular functions in $k[[u,v]]$, allowing power series in $u$ as coefficients when $a=0$, and then take fractions. In particular $g$ preserves the valuation. The same reasoning works after adding the third parameter $\tau$ and using the minimum increase for the three parameters.

\subsection{A Jacobian estimate}

\begin{lemma}\label{jac}
Let $\sigma$ have order $p$ on a normal projective variety over $k$. Suppose it preserves a prime divisor with valuation ring $R$ and that $\nu(\sigma^*z-z)\ge\delta\ge1$ for $z\in R$. At that prime, the divisor of a rational top form on the quotient pulls back with coefficient at most the order of the pulled-back form minus $(p-1)\delta$.
\end{lemma}
\begin{proof}
The quotient is finite and normal. There is a unique prime above the image prime, since the group is transitive above it. Thus $R$ is finite free of rank $p$ over the quotient DVR $S=R^\sigma$. Write $ef=p$ for the ramification index and residue degree. If $e=p$, the successive powers through degree $p-1$ of a uniformizer give a basis modulo $\mathfrak m_S$ by the valuation filtration. If $f=p$, lift a generator of the residue extension, which is simple by prime degree, even in the inseparable case. In both cases Nakayama's lemma gives $R=S[z]$ for the chosen element $z$. The derivative of its minimal polynomial at $z$ is
\[
                             \prod_{i=1}^{p-1}(z-\sigma^{i*}z)
\]
and has order at least $(p-1)\delta$. It generates the zeroth Fitting ideal of $\Omega_{R/S}$. At the two generic points of divisors the varieties are smooth over $k$, so the same ideal is generated by the determinant of the map on absolute differentials. This gives the claimed order difference.
\end{proof}

We recall the model we use for a monomial valuation with primitive weights $w_1,\ldots,w_t>0$ on local equations $x_1,\ldots,x_t$ of the centre. Blow up the ideal generated by $x_i^{L/w_i}$ for $L$ a common multiple, and normalize. For a point this ideal extends by the unit ideal away from the point. For a curve times $O$ use the corresponding powers of the two Cartier ideals. The result $B$ is normal projective with a single exceptional prime $F$. In codimension one we need only the following description.

Before normalization the exceptional locus is irreducible as a set, by the projective bundle formula for the normal cone of the regular sequence, also when the thickened centre is singular. Any exceptional prime after the finite normalization must dominate that locus. Near a general point of the centre use the coordinate chart \'etale over affine space, with an extra coordinate along the centre in the curve case. Where all ratios of the pure powers are invertible, take Laurent monomial coordinates $\lambda,z_1,\ldots,z_{t-1}$ given by a basis of the exponent lattice with weights $1,0,\ldots,0$. The normalized chart in the transverse variables is
\[
                     k[\lambda,z_1^{\pm1},\ldots,z_{t-1}^{\pm1}].
\]
Indeed the ratios span a finite-index sublattice of the weight-zero lattice, and any nonnegative-weight monomial has a positive power in the original chart ring. The displayed ring is normal with the same fraction field. Normalization commutes with \'etale base change. Thus over the centre the open exceptional chart is a torus in the transverse ratios, with equation $\lambda=0$. This proves the assertion about $F$. The change of variables has determinant $\pm1$ on logarithmic differentials. A local volume generator therefore acquires order $\sum w_i-1$ on $F$, in all characteristics.

Suppose a cyclic action on the original variety preserves this valuation. Normalize the closure of the joint graph of all translates of the blowup model over the original variety, taking the component given by the open off the centre. This gives an equivariant projective modification. Its projection back to $B$ is an isomorphism over an open containing every codimension-one point, by normality and proper birationality. The unique prime over the generic point of $F$ is stable. Let $W$ be the finite group quotient of the modification. The map $B\dashrightarrow W$ is a morphism between smooth loci away from a subset of codimension at least two in $B$, since the quotient is finite and normal. Also $W$ maps to the original quotient and agrees with it off the image of the centre. We apply Lemma~\ref{jac} on this model. This procedure does not require the pure-power ideal itself to be invariant.

\subsection{A curve of negative canonical degree}

We prove the geometric assertions of Theorem~\ref{criterion}. A volume generator on $X$ is invariant since the only $p$th root of unity in $k$ is one. It descends as a rational form by separability of the quotient. For a point centre take the model just described with weights $a,b$. The pullback of the divisor of the descended form on the smooth open of $W$ has coefficient at most
\[
                        a+b-1-(p-1)d\le -1
\]
on $F$ by \eqref{bound}. At the other primes its coefficients are nonpositive, by regularity upstairs and the Jacobian formula. For a curve centre use $X$ itself, with negative coefficient along that curve by Lemma~\ref{jac}. Over the algebraic closure of the function field take a general sufficiently ample smooth curve through the specified geometric generic point. It meets the negative divisor, misses the bad set of codimension at least two and is contained in no other divisor of the form. Its map to $W$ has negative canonical degree. Miyaoka--Mori bend and break in the form of \cite[Theorem~1.16]{debarre} gives a rational curve on $W$ through the specified point. This theorem allows a projective target smooth along the test curve. Since the specified point lies over the open of isomorphism, the rational curve has nonconstant image on $X/g$.

Now put $A=X\times C$, $\sigma=(g,j)$ and $Q=A/\sigma$. For the centre times $O$ take primitive weights
\[
   (ma,mb,c),\qquad m=\frac{r}{\gcd(r,d)},\qquad c=\frac{d}{\gcd(r,d)}
\]
on $u,v,\tau$, omitting the first weight for a curve centre. Write $D$ for the strict transform of $X\times O$ in $B$. The product volume form has divisor $n(X\times O)$ on $A$ and descends to $Q$. At $F$ the increase for differences is at least $md=rc$. By Lemma~\ref{jac} the pullback to the good open of $B$ of the canonical divisor on $W$ given by the descended form satisfies
\begin{align}
    K_W\big|_B &\le nD+\bigl(m(a+b)+(n+1)c-1-(p-1)rc\bigr)F \nonumber\\
               &= nD+\bigl(m(a+b)-pc-1\bigr)F\ \le\ nD-F. \label{pole}
\end{align}
Here $K_W|_B$ denotes pullback by the morphism on this open. Away from the inverse image of $X\times O$ the map is defined into the smooth locus everywhere, since the action there is free.

To use \eqref{pole} even when $n>0$, we construct a smooth projective curve mapping to the good open, through the geometric generic point $(x,e)$ of $A$ over $\Omega=\overline{k(A)}$, meeting $F$ and missing $D$. All choices in the construction are made over $\Omega$.

First choose a curve on $X$ through $x$ with a single branch at the centre point $o$ of orders $(a,b)$ and prescribed nonzero value $\lambda_0$ for $u^b/v^a$ on that branch. In the curve-centre case take $o$ general on the centre and choose a smooth ample curve through $x$ transverse there to the centre. In the point case prescribe the jet
\[
                     u^b-\lambda_0v^a+\text{terms of weight greater than }ab .
\]
A sufficiently high power of a very ample bundle permits this and an independently prescribed simple jet at $x$. A general member is smooth elsewhere by Bertini, since the ideal of the finite jet conditions twisted down by one very ample factor is generated by global sections for sufficiently high degree. The indicated initial binomial is irreducible by coprimality, so the completed local equation is irreducible by taking initial forms. The curve is connected by ampleness and Serre vanishing in sufficiently high degree, hence integral. On the normalized weighted chart the binomial after removal of the exceptional monomial cuts the torus at one simple point, since $(b,-a)$ is primitive. The strict transform there is smooth transverse to the exceptional divisor. This proves the branch assertion, also when an exponent is a multiple of $p$.

Let $R$ be the normalization and $P$ the point over $o$. Choose $M=u^i v^j$ with $ia+jb=1$, taking $M=v$ in the curve case. Then $M$ is a parameter on $R$ at $P$. For large $N$ choose rational functions on $R$ and $C$ with sole poles $P,O$ and leading terms
\[
                         A_0 M^{-cN},\qquad B_0\tau^{-mN}
\]
for prescribed nonzero constants. Require equal values and nonzero derivatives at the points over $x$ and $e$, respectively. These conditions follow from Riemann--Roch. In the fibre product over $\PP^1$ take the normalization of a component through the prescribed pair. It is finite and surjective over each curve. At every point over $O$ we have
\[
       c\operatorname{ord}(M)=m\operatorname{ord}(\tau),\qquad
               (M^c/\tau^m)^N=A_0/B_0\quad\text{in the residue field}.
\]
Thus the contact orders in $A$ are proportional to the primitive weight vector. The map lifts by properness to $B$ and at each such point lands on the open torus of $F$, away from $D$.

For a point centre the ratios $u^b/v^a$ and $M^c/\tau^m$ give coordinates on that torus, since $\gcd(m,c)=1$. For a curve centre use the point $o$ and $v^c/\tau^m$. The closed bad subset on this open of $F$ is proper. Its image under raising the last coordinate to the $N$th power is still closed and proper by finiteness. Choose the first coordinate and $A_0/B_0$ outside this image. More precisely, choose $\lambda_0$ or $o$ first so that the bad set in the last torus coordinate is finite. This is independent of $N$. Once $R$ and $N$ are fixed, avoid the $N$th powers of this finite set by the free ratio $A_0/B_0$. Consequently all points over $O$ lie in the good open. By \eqref{pole} the curve maps to $W$ with negative canonical degree. Bend and break again gives the required rational curve, now on $Q$.

\section{A Chow projector through curves}\label{projector}

We use correspondences acting from the first factor to the second. In the contravariant convention $\CH^{\dim U+j}(U\times V)$ gives maps $h(U)\to h(V)(j)$. We allow Tate twists in all factorizations. A correspondence over $k$ that kills the generic zero-cycle after extension to an algebraic closure of a function field restricts to zero over the function field itself. In fact the rational equivalence descends to a finite extension and pushforward multiplies by its degree. Localization and the direct limit over opens then give support on a proper closed subset in the first variable. This is the decomposition method of Bloch and Srinivas \cite{bs}. For the generic-point description in birational motives see Kahn and Sujatha \cite[Lemma~2.3.6 and Theorem~2.4.1]{ksu}.

\begin{lemma}\label{prod}
Let $S,T$ be smooth projective surfaces over an algebraically closed field. Every divisor correspondence on $S\times T$ factors through a sum of twisted motives of points and curves.
\end{lemma}
\begin{proof}
Remove its restrictions to the axes through two base points by subtracting pullbacks, which factor through points. A normalized line bundle corresponds by the Picard functor and see-saw to a homomorphism
\[
                         \Alb(S)\longrightarrow\Pic^0(T)_{\rm red}.
\]
It factors up to isogeny through a Jacobian. Indeed a smooth ample curve in $S$ gives a surjection of its Jacobian onto $\Alb(S)$, which splits up to isogeny by complete reducibility. For the surjection, a positive-dimensional quotient of $\Alb(S)$ killing the curve would give a nonconstant map out of $S$ contracting it, contrary to ampleness by pulling back a general ample divisor. Use normalized divisors on $S\times C$ and $C\times T$ for the two maps, identifying the Jacobian of $C$ with both $\Pic^0(C)$ and $\Alb(C)$. The composite divisor induces the desired homomorphism. On a point of $S$ minus the base point, the first divisor gives a degree-zero divisor class on $C$, and the second sends that class to its prescribed image. A remaining difference pulled back from the factors again goes through points.
\end{proof}

The next dimension bound also follows from the criterion of Vial \cite[Lemma~3.7 and Remark~3.9]{vial}. The support just obtained forces vanishing on zero-cycles after extension to a universal domain by moving away from the support, and symmetry gives the dual bound. We give the direct correspondence.

\begin{lemma}\label{cut}
Let $A$ be a smooth projective threefold over an algebraically closed field. A symmetric idempotent $P_0\in\CH^3(A\times A)$ killing the generic zero-cycle factors through twisted motives of points and curves.
\end{lemma}
\begin{proof}
The support in the first variable gives $P_0=\Gamma\circ{}^t\Gamma_f$ for a map $f:S\to A$ from a disjoint union of smooth projective surfaces and a cycle $\Gamma\in\CH^2(S\times A)$. Indeed resolve the first projection of each component of the support and take the strict transform over its generic point. Pad projections of smaller dimension with projective spaces, using a fixed point in each added space. The pushforward is the original cycle. This only uses resolution of surfaces \cite[Introduction, Theorem]{lipman}. By symmetry and idempotence,
\[
                 P_0=\Gamma_f\circ({}^t\Gamma\circ\Gamma)\circ{}^t\Gamma_f .
\]
The middle correspondence has codimension $2+2-3=1$ on $S\times S$. Apply Lemma~\ref{prod}.
\end{proof}

\subsection{Specialization of the orbit}

\begin{proof}[Completion of the proof of Theorem~\ref{criterion}]
Write
\[
          P_X=\frac1p\sum_{i=0}^{p-1}\Gamma_{g^i},
          \qquad V=h^1(C),\qquad
          P=\left(\frac1p\sum_{i=0}^{p-1}\Gamma_{\sigma^i}\right)
                          \circ(1\otimes\pi_1^C)
\]
where $\pi_1^C=\Delta_C-O\times C-C\times O$. Both averages are symmetric idempotents and $P$ is one as well since $j$ fixes $O$.

For either quotient, along a rational curve through the image of the geometric generic point take the pullback of the free orbit cover to the open of its parameter line where it is free. Close it in the finite fibre product with the entire parameter line, keeping the schematic closure of this open. The cover so obtained is finite flat of degree $p$ by torsion-freeness over the smooth line. Thus its fibres push to rationally equivalent zero-cycles upstairs.

For $X/g$, intersect the rational curve with a fixed ample divisor defined over $k$. It follows that $P_X$ applied to the generic point is supported, up to rational equivalence, on the inverse image of this divisor. Norm and localization give a decomposition into correspondences supported on curves in the first or second variable. Each factors through twisted curves and points by normalizing the projections to those curves and using transposition for the second variable. In particular the image of $P_X$ in $H^2$ is algebraic. Since $P_X$ is symmetric and preserves divisor classes, it kills the transcendental space $T_X$ orthogonal to them. Here and below one can use any prime-to-$p$ \'etale realization.

For $Q$ consider the composite of the rational curve with $Q\to C/j$. If it is constant, it lies over the free orbit of the generic point of $C$. After choosing a lift of this orbit the fibre is $X$. Thus there is a rational curve through the geometric generic point of $X$, first over $\Omega$, hence over $\overline{k(X)}$ by finite type of the scheme of maps of the given degree with prescribed value at $0$. Intersecting with a fixed ample divisor as above gives a factorization of $\Delta_X$ through twisted curves and points. In this case $T_X=0$.

Otherwise specialize the free orbit along the parameter line to a point above the image of $O$ in $C/j$. We get
\[
                \sum_{i=0}^{p-1}[\sigma^i\eta_A]\ \sim_{\rm rat}\
                     \text{a cycle supported on } (X\times O)_\Omega .
\]
A nonreduced special fibre is allowed. Since $P$ kills the right side and $P\circ\Gamma_\sigma=P$, it kills the generic zero-cycle. Hence $P$ factors through twisted curves and points by Lemma~\ref{cut}.

On $V$, the trace in the tensor category of each nonidentity power of $j$ is $2g_C/(p-1)$. In fact the average is zero in realization since $C/j=\PP^1$ (use pullback and pushforward), the identity has trace $-2g_C$ with the graded symmetry, and all nonidentity powers are conjugate. For odd $p$ use $(w,s)\mapsto(aw,\sqrt a\,s)$ for $a\in\F_p^\times$. Scalar traces are detected by realization. Thus in Chow the partial trace is
\begin{equation}\label{trace}
                   \Tr_V P=-\frac{2g_C}{p-1}(1-P_X).
\end{equation}
This is an identity of correspondences, since the partial trace acts term by term on the displayed expression for $P$. If $P$ factors through $N$ on $h(X)\otimes V$, its trace factors through $N\otimes V^\vee$, by inserting coevaluation and evaluation. This proves abelian type of $h(X)$, including the $P_X$-part treated above. It implies Kimura finite-dimensionality \cite{kim,vial}.

We give the remaining steps in Chow. We recall the pure parity argument for Kimura nilpotence \cite[Proposition~7.5]{kim}. On an even or odd Kimura object, any endomorphism $z$ with zero realization is nilpotent. Indeed take a vanishing alternating or symmetric power of order $t$, compose the unnormalized antisymmetrizer or symmetrizer with $1\otimes z^{\otimes(t-1)}$, and trace over the last $t-1$ entries. A closed cycle wholly on those entries contributes $\Tr(z^i)=0$. The $t$-cycles remain and give $\pm(t-1)!\,z^{t-1}=0$. For a finite-dimensional object with realization of pure parity, the Kimura summand of the wrong parity vanishes by this same argument with its identity. Its realization is zero since a vanishing alternating power forces even realization and a vanishing symmetric power forces odd realization.

We claim that
\begin{equation}\label{vdual}
              V^\vee\otimes V=V\otimes V(1)\simeq\mathbf 1^{\oplus(2g_C)^2}.
\end{equation}
Work first over $\F_{p^4}$. Frobenius on $H^1$ is semisimple and scalar there. Tate's homomorphism theorem \cite[Main Theorem]{tate} applied to the Jacobian gives divisor correspondences spanning all endomorphisms after coefficient extension, using the Picard description in Lemma~\ref{prod} for curves. Choose rational cycles giving a basis after extension. Duality and the nonsingular trace pairing give an inverse matrix with rational entries. This splits off the displayed units in Chow, since maps between units are detected by realization. The complement is even with zero realization, hence zero. Base change gives \eqref{vdual} over $k$.

Put $M=t_2(X)\otimes V(1)$. Tensor the factorization in \eqref{trace} with $V(1)$ and project to $M$ on both ends. After rescaling the composite acts as the identity in realization, since $P_X$ kills $T_X$. By \eqref{vdual} it factors through twisted curves and points. In the constant-composite case $M$ has zero realization, with the same conclusion. Only the untwisted degree-one parts contribute in degree one. Inserting those projectors gives Chow maps
\[
                    M\xrightarrow{a}\bigoplus h^1(C_i)
                        \xrightarrow{b}M
\]
with $ba$ the identity in realization. By the nilpotence argument replace $b$ by $(ba)^{-1}b$. The degree-one category of curves identifies via normalized divisors with Jacobians up to isogeny, with the appropriate opposite convention. An idempotent cuts out an abelian subvariety up to isogeny. This gives \eqref{degreeone}, with dimension read from the realization. The zero abelian variety is allowed.
\end{proof}

We will use two consequences of this argument. First, the conclusions pass along an isomorphism of rational Chow motives of K3 surfaces. The maps and their transposes preserve divisors, so the isomorphism identifies the transcendental realizations. Insert the transcendental projectors and use the same nilpotence argument. Second, if a K3 surface is dominated by a ruled surface, resolving the map gives a retraction through the motive of a blown-up ruled surface by pullback and pushforward. The degree is invertible in $\Q$ even for an inseparable map. Its degree-two image is algebraic, so the conclusions hold with $B_X=0$.

\section{Surfaces satisfying the criterion}\label{surface}

\subsection{Passing to the Jacobian}

A K3 surface with a nonzero isotropic class in $\NS(X)$ admits a genus-one fibration, and the condition always holds if $\rho(X)\ge5$ \cite[Proposition~12.8 and Corollary~12.9]{ss}. The base is $\PP^1$ since $H^1(X,\OO_X)=0$. A K3 fibration by curves of genus one is relatively minimal. The canonical bundle formula for the Jacobian fibration $J$ and equality of Euler characteristics give
\[
             R^1 f_{J*}\OO_J=\OO(-2),\qquad
             \omega_J=\OO_J,\qquad H^1(J,\OO_J)=0
\]
by \cite[Propositions~7.14 and~7.19]{kaw}. Thus $J$ is a K3 surface. Kawabe's theorem \cite[Theorem~1.4]{kaw} gives $h(X)\simeq h(J)$ in rational Chow motives. Nonordinarity passes to $J$ by the slope-zero criterion in rational crystalline cohomology.

If the fibration is quasi-elliptic, the geometric generic fibre is rational \cite[\S12.8]{ss}. Its parametrization is defined after a finite extension of the function field. Hence a ruled surface dominates $X$, and we are done. In the elliptic case we may therefore work with the elliptic K3 surface $J$ with its section.

\subsection{Inversion in characteristic two}

Temporarily write $X$ for an elliptic K3 surface in characteristic two with zero section $O_X$. Inversion on the generic fibre extends to an automorphism $g$ of $X$, since a birational map of smooth minimal K3 surfaces is an isomorphism. In the following local computation write $O=O_X$.

\begin{lemma}\label{hasse}
If $X$ is nonordinary, there is a local coordinate $u$ at some point of $\PP^1$ and a local Weierstrass presentation
\begin{equation}\label{weier}
              y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6
\end{equation}
with $a_1=u^2 b$ and all $b,a_i$ regular there. No condition on $a_3$ at this point is needed.
\end{lemma}

\begin{proof}
Write $f:X\to\PP^1$. The rank-one sheaf $L=R^1 f_*\OO_X$ has $h^0=0$ and $h^1=1$ by Leray. Thus it has no torsion and is $\OO(-2)$. Linearized Frobenius $F^*L\to L$ is a section of $\OO(2)$. In an affine coordinate $t$ write it as $b_0+b_1t+b_2t^2$. On $H^1(\PP^1,L)$ the generator represented by $1/t$ maps to the class of $(b_0+b_1t+b_2t^2)/t^2$, so nonordinarity means $b_1=0$. The section either vanishes identically or has a double zero.

We recall the local description to include a zero over a singular fibre. We have $f_*\OO_X(O)=\OO$ by the generic fibre and the absence of vertical poles. The boundary map from the normal bundle $\OO_O(O)=\OO(-2)$ to $L$ is an isomorphism. Hence $R^1 f_*\OO_X(jO)=0$ for all $j\ge1$, using the section sequences successively. Locally on the base one obtains functions $x,y$ with poles of orders two and three along $O$ and unit leading coefficients. Their powers of different pole orders give the usual bases through order six and the relation \eqref{weier}, after normalizing the leading terms. These coordinates give the Weierstrass model near the section. In particular $Y=y/x^2$ is a local fibre parameter there.

The principal part $y/x$ at the section gives a frame of $L$. In its square, the term $x$ is a function with no other poles on this neighbourhood of fibres and hence gives zero under the boundary map. Equation~\eqref{weier} gives
\[
                       (y/x)^2=x+a_1(y/x)+\text{regular terms}
\]
along $O$. Thus the local coefficient of linearized Frobenius is $a_1$. Taking $u$ at the double zero, or at any point in the identically zero case, proves the lemma.
\end{proof}

Near the section put $v=1/x$, and use regular parameters $u,Y=y/x^2$. The equation and the action give
\[
         Y^2+(a_1 v+a_3 v^2)Y=v+a_2 v^2+a_4 v^3+a_6 v^4,\qquad
             g^*Y-Y=a_1 v+a_3v^2.
\]
Since $v$ has order at least two and $a_1$ is divisible by $u^2$, the difference has order at least four. Use weights $(1,1)$ on $u,Y$. Then $d\ge3$ and \eqref{bound} holds. This proves part one of Theorem~\ref{main}.

\subsection{Double planes}

A smooth double plane in Theorem~\ref{main} is a K3 surface. Indeed projection to the plane is finite flat with direct image of the structure sheaf $\OO\oplus\OO(-3)$ and one applies adjunction in the total space of $\OO(3)$. In an affine chart write the equation after subtracting the value of $W$ at a point above $c_3=0$ as
\[
                     Y^2+c(u,v)Y=f(u,v).
\]
The deck involution fixes $u,v$ and adds $c$ to $Y$. At a singular point of the cubic the differential of $f$ is nonzero by smoothness. Choose the plane coordinates so that this differential is a nonzero multiple of $dv$. Thus $u,Y$ are regular parameters and $v$ has order at least two.

For three concurrent lines take their common point. With weights $(2,1)$ on $u,Y$, $v$ has weight at least two, so $c$ has weight at least six. This gives $d\ge5$ and \eqref{bound}. For a repeated line choose a point on that line where the derivative of the restriction of $f_6$ vanishes. This derivative is a section of $\Omega^1_{\PP^1}(6)=\OO(4)$ since differentiation kills sixth powers in changes of frame. Thus such a point exists. We may take $v=0$ to be the line. For weights $(1,1)$, $c$ has order at least four, so again $d\ge3$. This proves part two. The latter argument also works at a tangency of a line and a smooth conic if the derivative along the common tangent vanishes. Indeed in coordinates with this tangent $v=0$, the product $c$ belongs to $(v^2,u^2v)$.

\subsection{Odd characteristic}

\begin{proof}[Proof of part three of Theorem~\ref{main}]
Suppose $g$ has order $p$ with $p$ odd. On a pointwise fixed curve the normal action is trivial, since it has $p$-power order on a line. Thus $d\ge1$ for the curve valuation and \eqref{bound} holds.

Assume now the fixed locus is finite. By Dolgachev--Keum \cite[Theorem~2.4]{dk} there are one or two fixed points. The quotient with two fixed points is an RDP K3 surface, meaning a surface whose only singularities are rational double points and whose resolution is K3. With one fixed point the quotient is rational or an RDP K3 surface. By Matsumoto \cite[Theorem~6.13]{mat}, for a smooth K3 source and an RDP K3 quotient in odd characteristic the only possibilities are $p=3,5$ and both surfaces have height one. This is excluded by our assumptions.

We are left with one fixed point and rational quotient. Dolgachev--Keum \cite[Proposition~2.9]{dk9} give a $g$-invariant genus-one fibration. As above we may assume the generic fibre is smooth. On its Jacobian $J$, the induced action $g_J$ preserves the zero section and covers the same base automorphism. This follows on the generic fibre by functoriality, then by minimality on $J$.

If $g_J$ is nontrivial, take the point of its zero section over a fixed base point. Write $u$ for a base parameter and $v=0$ for the section near that point. The base and normal characters are trivial. In these regular parameters
\[
        g_J^*u=u+O(u^2),\qquad
        g_J^*v=v+Auv+Bv^2+O((u,v)^3)
\]
and every term in $g_J^*v$ is divisible by $v$. A unit times $du\wedge dv$ is invariant. The unit is unchanged modulo the square of the maximal ideal, so the linear terms of the Jacobian determinant vanish. The coefficient of $v$ is $2B$, hence $B=0$. Weights $(2,1)$ give $d\ge2$, so $pd\ge6=2(2+1)$ and Theorem~\ref{criterion} applies to $J$.

Finally suppose $g_J=1$. Then $g$ acts on the generic torsor by translation by a nonzero $p$-torsion point. Indeed over a separable closure this follows from the description of automorphisms of an elliptic curve, and the translation descends. The quotient generic fibre $T'$ is a torsor under the quotient elliptic curve. Take a rational divisor $D'$ of degree $b>0$ on $T'$ over the base function field. The map
\[
              P\longmapsto\OO_{T'}(bP-D')
\]
to its Jacobian is nonconstant, even if $p$ divides $b$. Compose with the dual of the quotient isogeny. This gives a dominant rational map $X/g\dashrightarrow J$ from a rational surface. The ruled case finishes the proof.
\end{proof}

For comparison, at an isolated fixed point in characteristic at least seven one can apply Theorem~\ref{criterion} directly. Identity tangent action permits weights $(1,1)$. Otherwise take parameters $u,v$ with linear action $u\mapsto u+v$, $v\mapsto v$. Weights $(2,3)$ give $d\ge1$, enough if $p\ge11$. For $p=7$ let $b$ be the coefficient of $u^2$ in $g^*v-v$. The degree-one term of $g^*-1$ on the weighted graded ring is the derivation $D=v\partial_u+bu^2\partial_v$, by the product rule modulo higher weights. Since $(g^*-1)^7=0$,
\[
                      0=D^7u=80 b^3u^3v+20 b^2v^3 .
\]
Thus $b=0$ and weights $(1,2)$ give $d\ge1$, as required. In fact $p\le11$ whenever such an action exists \cite[Theorem~2.1]{dk9}.

\section{Chow groups over extension fields}\label{groups}

\begin{proof}[Proof of Corollary~\ref{zero}]
Let $\mathbb L=\mathbf 1(-1)$. For two surfaces in the theorem, $t_2(X)\otimes t_2(X')$ is a summand of
\[
                      h^1(B_X)\otimes h^1(B_{X'})\otimes\mathbb L
\]
by \eqref{degreeone} and \eqref{vdual}. Write $h^2(X)$ for $t_2(X)$ together with the divisor part. Thus $h^2(X)\otimes h^2(X')$ is a retract of sums of $h(S)\otimes\mathbb L$ with $\dim S\le2$. Indeed $h^1$ of each abelian variety is a summand of $h^1$ of a curve, and if at least one factor is algebraic the assertion follows using that factor's $\mathbb L$. For $c$ degree-two factors, pairing them in any order gives a retraction through sums of
\[
                 h(Z)\otimes\mathbb L^{\otimes b},\qquad
                  b=\lfloor c/2\rfloor,\quad \dim Z\le 2c-2b .
\]

For each $X_i$ choose a point $x_i$ and the projector $p_i=X_i\times x_i$ onto the top motive. Expand the diagonal of the product using $p_i$ and $1-p_i$. The terms with $1-p_i$ in $a'$ positions act by first projecting to those positions and then reinserting the remaining base points. On the $a'$ retained factors choose $c$ degree-two summands and $a'-c$ degree-zero summands. Their image on $\CH_r$ factors through sums of
\[
                            \CH^{2a'-r-b}(Z_K).
\]
These vanish if $r<2(a'-c)+\lfloor c/2\rfloor$, in particular if $a'>2r+1$. All the correspondence identities persist after arbitrary base change. This gives generation. For $r=0$ the degree and the projections minus the corresponding multiples of the base points give the inverse in \eqref{chzero}.

For the integral assertion, the fixed rational factorizations for two factors show that a fixed nonzero integer times $(1-p_i)\otimes(1-p_j)$ kills integral zero-cycles after every extension. Indeed clear the finitely many denominators in the factorizations and their rational equivalences before using the dimension vanishing. Over an algebraically closed field the degree-zero group is divisible, since differences of points come from Jacobians of curves. The projector therefore kills it integrally, and kills the base point as well. Expanding products of points on all factors gives \eqref{chzero} integrally. More generally the same argument gives integral generation of the algebraically trivial part of $\CH_r$ over algebraically closed fields by algebraically trivial cycles from at most $2r+1$ factors. Indeed clear denominators in every vanishing term of the projector expansion. Algebraically trivial cycles form a divisible group by the description with pointed curves, and all the projections and insertions preserve algebraic equivalence.
\end{proof}

The argument gives an unconditional support statement. On a product of $a$ such surfaces the whole prime-to-$p$ cohomology in degree $2m$ has coniveau at least
\[
                         \lfloor m/2\rfloor+\max(0,m-a).
\]
Indeed a term with $t$ top slots and $c=m-2t$ degree-two slots factors through a motive with Lefschetz power $2t+\lfloor c/2\rfloor=t+\lfloor m/2\rfloor$ and $t\ge m-a$. The return correspondences from such a twist project to supports of at least this codimension.

\subsection{Sharpness}

\begin{proposition}\label{sharp}
Let $Y=\prod_{i\in I} X_i$ be a nonempty product of arbitrary K3 surfaces over $k$, with chosen base points. Put
\[
    P=\bigotimes_{i\in I}(\Delta_{X_i}-x_i\times X_i-X_i\times x_i),\qquad
    d_I=\left\lfloor\sum_{i\in I}(1-1/h_i)\right\rfloor ,
\]
where $h_i$ is the height and $1/\infty=0$. There exist $j\le d_I$ and a field extension $K/k$ such that $P_*\CH_j(Y_K)\ne0$. In particular some $j$-cycle is outside the span of insertions from proper subproducts. For surfaces as in Theorem~\ref{main} of height two the least such $j$ is exactly $\lfloor |I|/2\rfloor$. Thus the bound $2r+1$ in Corollary~\ref{zero} is optimal.
\end{proposition}
\begin{proof}
Suppose $P_*\CH_j(Y_K)=0$ for all $K/k$ and $j<b$. We show that $P$ is supported up to rational equivalence in codimension at least $b$ in the first variable. Inductively assume first projections have codimension at least $j<b$. For a component with first projection $W$ of codimension $j$, take its class on $W\times Y$. Its generic fibre is a $j$-cycle over $k(W)$. Apply $P$ on the second factor. Its action, defined using the diagonal of the smooth $Y$, commutes with restriction to opens in $W$ even when $W$ is singular. The resulting generic fibre vanishes. By localization the new support lies over a proper subset of $W$. Higher codimensions persist. After pushforward we have represented $P^2=P$, completing the induction.

By symmetry the same support bound holds in the second variable. Choose for each irreducible second projection $Z$ a smooth projective alteration $Z'\to Z$ \cite[Theorem~4.1]{dj}. The corresponding cycle lifts rationally to $Y\times Z'$ by taking a closed point of the alteration fibre over the function field of that component, then closure and division by degree. Its crystalline action in degree $q$ therefore factors through $H^{q-2c}_{\cris}(Z')(-c)$ with $c=\operatorname{codim}_Y Z\ge b$. All image slopes are at least $b$. But the least slope on the image of $P$ is $\sum_{i\in I}(1-1/h_i)$ by the K3 slope formula \cite[Proposition~6.17]{lied}. Taking $b=d_I+1$ gives a contradiction. The projector kills insertions from every proper subproduct. For height two, Corollary~\ref{zero} supplies vanishing for all lower $j$ under the stated hypotheses.

Such surfaces exist. In characteristic two take the Kummer surface of the product of $E_s:y^2+y=x^3$ and $E_o:y^2+xy=x^3+1$. Their traces over $\F_2$ are $0,-1$. The product is almost ordinary, so its Kummer resolution is K3 with the exterior square of the product's $H^1$ and sixteen additional divisor classes in $H^2$ \cite[\S4.2 and Corollary~4.5]{ls}. One may lift the two smooth Weierstrass cubics to $\Z_2$ for that reference. The slopes are $1/2,1,3/2$ with multiplicities $2,18,2$ by Katz--Messing \cite[Theorem~1]{km}. This gives height two and Picard rank at least sixteen. Take $2r+1$ copies of this surface.
\end{proof}

\section{Mixed products over finite fields}\label{mixed}

\subsection{Comparing two surfaces}

\begin{proposition}\label{twist}
For any two K3 surfaces $X,Y$ over a finite field satisfying Theorem~\ref{main} geometrically, all Frobenius-equivariant maps $T_X\to T_Y$ in prime-to-$p$ cohomology are induced by cycles after coefficient extension. In particular rational Tate holds on $X\times Y$ over every finite extension, including the rational crystalline assertion. This does not use higher Tate for abelian varieties.
\end{proposition}
\begin{proof}
The data of \eqref{degreeone} descend to a common finite extension, including the finite list of rational equivalences. Given a Frobenius-equivariant map $f:T_X\to T_Y$, tensor it with the identity of $H^1(C)$ and twist. This is now a comparison between degree-one spaces. Tate's homomorphism theorem \cite[Main Theorem]{tate} supplies this map by algebraic correspondences with coefficient extension. Take the partial trace on the curve slot and divide by $-2g_C$ in the graded convention. This gives $f$ algebraically. A normalized trace on fields returns it to the field of definition. By Poincar\'e duality this supplies the transcendental pair classes. Likewise any Frobenius map $\Q_\ell(-1)\to T_X$ becomes a comparison between $H^1(C)$ and $H^1(B_X)$ by tensoring with $H^1(C)(1)$. Return by partial trace. The original map has algebraic image in $T_X$, hence vanishes by the nondegenerate divisor pairing. This works after every finite extension. Thus all remaining classes come from divisors, units and points by K\"unneth. The crystalline argument below applies also to this pair, since semisimplicity is already supplied by the abelian retractions.
\end{proof}

\subsection{All degrees with the abelian theorem}

\begin{proof}[Proof of Theorem~\ref{finite}]
All the data giving the motivic splittings descend to a common finite extension. This includes the finitely many rational equivalences witnessing the identities. A curve with a point has motive a sum of two Tate motives and its degree-one motive, which is a summand of the motive of its Jacobian. Consequently $h(Y)$ over that extension is a retract of a sum of twists of abelian motives. This works for any number of factors by tensoring the splittings.

At a prime $\ell\ne p$, invariant classes lift via the inclusion in the retract. Their images on the abelian varieties are algebraic by the abelian input \cite[Theorem~3.1]{milne}, using \cite{hs,oai}. Apply the return correspondences. A normalized trace from a common finite extension gives the statement over any requested finite extension of $k_0$. Frobenius is semisimple, since a positive power acts semisimply on the ambient realizations.

For clarity, let $L$ be the finite extension on which the retraction is defined, and let $k'$ be any prescribed finite ground field for $Y$, enlarging $L$ to contain $k'$. The motive over $k'$ is itself of abelian type in the sense of \cite[Notation~1.2]{kah}. Indeed $Y_L$ regarded as a $k'$-variety contains $h(Y_{k'})$ as a summand by pullback and normalized pushforward. The correspondences over $L$ still give their factorizations after composing the structure morphisms with $\operatorname{Spec}L\to\operatorname{Spec}k'$, viewing the same schemes over $k'$ and using the open and closed fibre products over $L$ inside those over $k'$. This is the category allowing abelian varieties over finite extensions. Kahn's Theorem~1.10 and Corollaries~2.1 and~2.2 \cite{kah} give the assertions on equivalences, poles and $K$-theory.

We spell out the crystalline assertion. Write $|k'|=p^a$. Over $k'$ take complementary rational cycles pairing in a nonsingular matrix of size the multiplicity of $p^{ar}$ on $H^{2r}_{\et}$, using semisimplicity, duality and the just proved Tate result. The same intersections give that many independent classes over $W(k')[1/p]$. By Katz--Messing \cite[Theorem~1]{km} this equals the algebraic multiplicity of $p^{ar}$ for $\varphi^a$ in crystalline cohomology. Thus the classes span the linear fixed space after twisting. The semilinear fixed space follows because $p^{-r}\varphi$ acts on coefficients of this basis by Witt Frobenius.

Finally ordinary Tate for $Y$ times arbitrary abelian varieties gives generalized Tate by the argument of Milne--Ramachandran \cite[Remark~1.4 and Theorem~1.10]{mr}. We include the details to handle weight zero and arbitrary multiplicities. For an eigenvalue $\lambda$ as in the statement, put $m=i-2r$ and $\beta=\lambda/q^r$. An integral nonzero Weil number cannot have negative weight. If $m=0$, Kronecker gives a root of unity, so ordinary Tate after finite extension supplies the classes. Take unions of conjugate supports. If $m>0$, any $m$th root of $\beta$ is an integral Weil number of weight one. By Honda--Tate \cite[Th\'eor\`eme~1]{ht} it occurs on $H^1$ of an abelian variety $B$ over the ground field. Thus $\beta$ occurs on $H^m$ of $Z=B^m$. Over splitting coefficients, semisimplicity gives Frobenius maps $H^m(Z)(-r)\to H^i(Y)$ with images spanning the $\lambda$-space. The cycle result on $Z\times Y$ supplies them by correspondences of codimension $\dim Z+r$. Their projections to $Y$ have codimension at least $r$, as required.
\end{proof}

\subsection{A refinement using the heights}

For the pure K3 product in Corollary~\ref{zero} over $k=\overline{\F}_p$, and with the abelian input, it suffices to keep subsets $I$ such that
\[
                d_I=\left\lfloor\sum_{i\in I}(1-1/h_i)\right\rfloor\le r ,
\]
where $h_i$ is the height and $1/\infty=0$. This still holds after arbitrary extension of $k$. For instance at heights at least three the group of one-cycles is generated by at most two factors.

Indeed use a common finite field of definition $\F_q$. On the tensor $U$ of $c$ degree-two motives indexed by $J$, all eigenvalues divided by $q^{d_J}$ are integral by the slope formula \cite[Proposition~6.17]{lied}. At each place above $p$ the normalized valuation of each degree-two eigenvalue is at least $1-1/h_i$, and integrality elsewhere is unchanged. Put $w=2c-2d_J$. As above, semisimplicity and Honda--Tate give a cohomological retraction of $U$ through sums of $h(Z)(-d_J)$ with $Z$ a product of $w$ curves. Use smooth ample complete intersection curves generating the abelian varieties and take as many copies as necessary. Enlarge the field for these choices, taking points when $w=0$. All maps are supplied by cycles with $\Q_\ell$ coefficients, since the additional curves are of abelian type.

To obtain a rational Chow retraction, take the finite rational span of composites of the rational cycles occurring in these maps, with the projectors inserted. Pair an unknown linear combination minus the identity with all complementary rational cycles. This system of rational equations in finitely many variables has a $\Q_\ell$ solution. A finite subsystem spans the equations, so there is a rational solution as well. The resulting difference is numerically zero, hence rationally zero by Theorem~\ref{finite} on the square, over a common finite extension. This proves the retraction in Chow. Base change it to any $K/k$ and use the dimension argument of Corollary~\ref{zero}, now with $b=d_J$. For $I$ the set of retained factors, $2(|I|-|J|)+d_J\ge d_I$, proving the refinement.

Together with Proposition~\ref{sharp} this determines the least $j$ for which the projector there acts nontrivially on $\CH_j$ over some extension. It is exactly $d_I$. The assertion concerns a choice of extension and gives no nonvanishing claim over the original algebraic closure of a finite field.

\subsection{The integral lattice of algebraic indices}\label{indices}

We describe what the theorem supplies for dependent eigenvalues. After a finite extension make all geometric divisors rational and kill the torsion subgroup generated by all normalized eigenvalues in the list. For each distinct K3 factor keep one $\alpha_j$ from each reciprocal pair of distinct nontorsion eigenvalues of Frobenius on $H^2(1)$. Keep separate slots for different surfaces. Let
\[
             \Gamma=\{u\in\Z^s:\ \textstyle\prod_j\alpha_j^{u_j}=1\}.
\]
For each $u$ take the ordered tensor block with $|u_j|$ copies of the $\alpha_j$-space for positive $u_j$ and the inverse space for negative $u_j$. Write $\Lambda$ for the indices for which cycles projected to this block and its opposite have a nonzero intersection number. Use coefficients in a splitting field and any one ordering. The projections use polynomials in Frobenius and the degree projectors.

\begin{corollary}\label{lattice}
For the K3 factors in any list in Theorem~\ref{finite}, $\Lambda=\Gamma$. This includes each primitive relation, even if there are common roots on different surfaces.
\end{corollary}
\begin{proof}
Frobenius invariance gives $\Lambda\subset\Gamma$. For $u\in\Gamma$ the two blocks lie in the Tate space and pair perfectly. By Theorem~\ref{finite} projected cycles span them after scalar extension. If all intersections of projected cycles vanished over the splitting field, they would still vanish after extension. Thus $u\in\Lambda$.
\end{proof}

Conversely, for products of powers of the listed K3 surfaces alone, this equality implies Tate by the square theorem and contraction. See \cite[Proposition~19]{long} for this formulation, \cite[Theorem~3.2]{li} for the monoid of algebraic indices and \cite[Theorem~3.10]{spm} for the quotient by relations internal to blocks. For an individual surface Baker \cite[Theorem~4.67]{baker} studies the index group with both signs and the associated phases.

\section{A mixed example with ten distinct labels}\label{example}

Here the integral lattice has a generator of length ten that cannot be obtained from shorter relations. We do not infer a lower bound on the length of a sufficient Tate test. The proof of the spectrum and the relation lattice does not use the classification.

\begin{proposition}\label{concrete}
Over $\F_2$ take the two elliptic surfaces
\[
       y^2+xy+a(t)y=x^3+b(t)
\]
given by
\[
\begin{array}{ccl}
 &a(t)&b(t)\\
\midrule
 X&t^6&t^{12}+t^{11}+t^8+t^6+t^4+t^2+1\\
 Y&t^6+t&t^7+t^5+t^3+t^2+t .
\end{array}
\]
Their smooth projective Weierstrass models are geometrically nonisomorphic K3 surfaces of height four and geometric Picard number two. Over $\F_{16}$ choose matching representatives of their reciprocal pairs. Then
\begin{equation}\label{fullgamma}
 \Gamma_{X,Y}=\bigl\{(u,v)\in\Z^{10}\times\Z^{10}:
                            u+v\in\Z\mathbf 1\bigr\}.
\end{equation}
With the abelian input of Theorem~\ref{finite}, $\Lambda_{X,Y}=\Gamma_{X,Y}$. Over $\F_{16}$ and every finite extension, for each $0\le j\le10$ the middle Tate space on $X^j\times Y^{10-j}$ modulo classes generated from products of fewer than ten copies of $X,Y$ has dimension
\[
                              2\cdot10!=7{,}257{,}600 .
\]
Here we allow pullback to positions, cup and exterior products, permutations and contractions. The classes are algebraic with the same input.
\end{proposition}

\begin{proof}
Write $D=a^4+a^3+b$. The change $x=x'+a$, $y=y'+a^2$ gives
\[
              y'^2+x'y'=x'^3+a x'^2+D.
\]
Thus $j=1/D$, and $D$ has degree 24 and is square-free in both cases. The only possible affine singularity on each bad fibre has $x'=y'=0$, where the base derivative is nonzero. The two tangent directions are distinct. These cubics are irreducible, since a polynomial solution of $y'^2+x'y'=x'^2(x'+a)$ is impossible by degree. At infinity use $x/t^4,y/t^6$. The coefficient of the new linear $y$ is a unit, and the fibre there is smooth. The projective cubic has a smooth point along the zero section, so we have a smooth elliptic surface with irreducible fibres. The fundamental bundle is $\OO(2)$ by the coordinate change, giving trivial canonical bundle and zero irregularity. Equivalently the residue generator $dt\wedge dx/(x+a)$ extends without zeros by this change of coordinates and adjunction, and relative duality gives $R^1 f_*\OO=\OO(-2)$.

Here are the point counts over $\F_{2^n}$.
\[
\begin{array}{c|rrrrr}
 n&1&2&3&4&5\\
\midrule
 \#X&9&33&81&289&1249\\
 \#Y&9&33&81&289&929\\
\midrule
 n&6&7&8&9&10\\
\midrule
 \#X&4161&16641&67841&260865&1050113\\
 \#Y&4161&16641&67841&265473&1050113
\end{array}
\]
For reproducibility, for each $x,t$ put $c=x+a(t)$. Count one solution in $y$ if $c=0$, and otherwise count preimages of $(x^3+b(t))/c^2$ under $z\mapsto z^2+z$. Add the section and the fibre at infinity. The accompanying \texttt{anc/verify.py} performs these loops directly, checks square-freeness and verifies the polynomial computations below.

Remove the fibre and section plane. The untwisted traces on the remaining twenty dimensions are the displayed counts minus $1+4^n+2^{n+1}$. Newton's identities give the first ten coefficients. Normalize the roots by dividing by two. The polynomial is reciprocal up to sign by duality, and the middle coefficient $3/2$ is nonzero, so the sign is positive. For $X$ the monic characteristic polynomial is $H(T)\bar H(T)$, for $Y$ it is $H(-T)\bar H(-T)$, where
\[
            H(T)=T^{10}-\tfrac{1+i}{2}(T^8+T^5+T^2)+i,
                       \qquad i^2=-1 .
\]
The slope calculation from the coefficients gives four normalized valuations $-1/4$, twelve zeros and four $1/4$'s, hence height four \cite[Proposition~6.17]{lied}.

Over $\Q(i)$ the ten roots $\beta_j$ of $H$ form a doubly transitive set. At $(61,i-11)$ the reduction is irreducible. At $(17,i-4)$ it has square-free factorization of degrees $1,9$. The first test gives transitivity, and the second gives an element transitive off a fixed point. These tests can be made using the degrees of $\gcd(H,T^{p^d}-T)$ for $1\le d\le10$. The conjugate roots are the inverses by purity, and $\prod\beta_j=i$.

The rational space of relations modulo roots of unity contains the constant line and is invariant under this doubly transitive group. The orthogonal complement to the constants is irreducible. Indeed the invariant matrices are constant on and off the diagonal, leaving no third independent projector. The relation space is proper since the normalized polynomial has a nonintegral coefficient. Thus the full lattice modulo torsion is $\Z\mathbf1$. This excludes any torsion root or torsion ratio between two different labels, including their inverses. In particular the fibre and section span the geometric divisor space. Passing to $\F_{16}$ gives the same representatives $\beta_j^4$ for both models and kills the constant relation's phase. This proves \eqref{fullgamma}.

The fibre $F$ and section $O$ have intersection matrix of determinant $-1$ and span the integral divisor lattice. The two isotropic lines are represented by $F$ and $O+F$. Only the first gives a nef ray, since $(O+F)\cdot O=-1$. Any isomorphism would therefore preserve the pencil and identify the two $j$-functions by an automorphism of the base. Their unique zero is at infinity, so this automorphism must be affine. Yet $D_Y$ has a term $t^{13}$, and $D_X$ after any affine change does not. The only powers above twelve in $D_X$ are 18 and 24, and both binomial coefficients at 13 are even.

Every invariant word on fewer than ten factors has $u+v=0$ by \eqref{fullgamma}. Such words are built from opposite pairs and algebraic insertions, so Proposition~\ref{twist} proves Tate below ten factors. This zero-sum condition is preserved by products, permutations and contractions. Indeed cup product in any one K3 removes transcendental labels together only when they are opposite. On ten factors, a nonzero $u+v$ must be $\pm\mathbf 1$, with every position transcendental and every label occurring exactly once, with the same sign. Each corresponding ordered eigenblock is one-dimensional. They account for exactly $2\cdot10!$ dimensions by K\"unneth. All are fixed over $\F_{16}$. Over $\F_2$ their normalized eigenvalues are $\pm i$, so they first become fixed in degree four. The dimension computation descends by scalar extension. Theorem~\ref{finite} and Corollary~\ref{lattice} give the algebraicity with the stated input.
\end{proof}

\section{Anisotropic double planes and a mixed relation}\label{planes}

We give examples of Theorem~\ref{main} outside the genus-one locus. The first has a multiplicative dependence with an ordinary Kummer surface, even though on each surface separately the distinct representatives are independent.

Over $\F_2$ take $X_i:W^2+x^3W=f_i$ in $\PP(1,1,1,3)$ for $i=2,4$, with the right sides homogenized to degree six using $x$. On $x=1$ they are
\begin{align*}
 f_2&=z+z^3+y+yz^2+yz^5+y^2z^3+y^3+y^5,\\
 f_4&=z^5+y+yz^5+y^2z+y^2z^3+y^5 .
\end{align*}
The projections are \'etale where $x\ne0$. At $x=0$ the right side is $yz^5$ with $y$-derivative $z^5$, and at $x=z=0$ its $x$-derivative is $y^5$. Both surfaces are smooth.

\begin{proposition}\label{aniso}
The subscripts give the geometric Picard ranks. Both divisor forms are anisotropic over $\Q$. The heights of $X_2,X_4$ are respectively five and four.
\end{proposition}
\begin{proof}
Let $t_n=\#X_i(\F_{2^n})-1-2^{2n}$. There is one point per base point over $x=0$. Thus, with $\Tr$ the absolute trace, we obtain $t_n=2^n+\sum_{y,z}(-1)^{\Tr(f_i(y,z))}$. The first eleven values are
\[
\begin{array}{crrrrrrrrrrr}
\toprule
X_2&4&8&16&32&-16&128&256&512&1024&8448&4096\\
X_4&4&8&-8&64&-96&128&256&-1280&-512&-512&15360\\
\bottomrule
\end{array}
\]
After removing the pullback of a line the traces on $H^2(1)$ are $t_n/2^n-1$. Newton's identities give the first eleven coefficients $b_j$ of the monic degree-21 characteristic polynomial, in descending order with $b_0=1$. Duality gives $b_{21-j}=\epsilon b_j$, and the pairs $(b_{10},b_{11})$ are $(-1/2,1/2)$ and $(1/2,1/2)$. On restoring the line, the two polynomials are
\[
            \tfrac12(T-1)^2 Q(T^5),\qquad \tfrac12(T-1)(T^3+1)D(T)
\]
where
\begin{align*}
 Q(T)&=2T^4+T^3-T^2+T+2,\\
 D(T)&=2T^{18}-2T^{17}-T^{14}+3T^{13}-T^{12}-T^{11}+2T^{10}-3T^9\\
     &\hspace{1.4em}+2T^8-T^7-T^6+3T^5-T^4-2T+2 .
\end{align*}
The reductions of $Q(T^5),D(T)$ modulo $3,5$ respectively are irreducible. The primitive polynomials have leading coefficient two, so have no torsion roots. The Newton polygons give the heights, and we have upper bounds two and four on the geometric ranks. The finite sums, polynomials and modular tests are checked in \texttt{anc/planes.py}.

Let $H$ be the pullback of a line. On $X_2$ the line $z=y$, $W=y^3$ gives a smooth rational curve $R$. We have $H^2=2$, $H\cdot R=1$, $R^2=-2$. This proves the rank and gives determinant $-5$ on a rational basis, hence anisotropy.

On $X_4$ let $A^3+A+1=0$ in $\F_8$. Code $b_0+b_1A+b_2A^2$ by $b_0+2b_1+4b_2$ for binary digits $b_i$. Choose $\delta$ with $\delta^2+\delta=3$ in this coding. The following rows give lines over an extension, with equations $z=ay+b$ and $W=\delta+h+h_1y+h_2y^2+h_3y^3$ on $x=1$.
\[
\begin{array}{ccrrrr}
\toprule
 a&b&h&h_1&h_2&h_3\\
\midrule
 2&4&0&6&7&5\\
 4&6&2&2&3&7\\
 6&2&6&4&5&3\\
\bottomrule
\end{array}
\]
Substitution at all eight values of $y$ suffices since the degree is at most six after eliminating $\delta$. At the unique intersection of any two base lines the displayed $W$-values differ. At infinity the slopes are distinct. This gives three disjoint smooth rational curves $R_i$ and
\[
             2(sH+\textstyle\sum t_iR_i)^2=7s^2-\sum(2t_i-s)^2 .
\]
The form is nondegenerate and anisotropic. Indeed seven is not a sum of three rational squares, by clearing denominators, dividing out powers of four and reducing modulo eight.
\end{proof}

\begin{proposition}\label{realmix}
Let $B$ be the Jacobian of the smooth projective curve over $\F_2$ given by
\[
                 w^2+w=(x^2+x+1)/(x^3+x+1),
\]
and $S$ the minimal resolution of $B/[-1]$. Both $X_2$ and $S$ have zero individual relation lattice. On their mixed products over $\F_{32}$ the full lattice in suitable representatives is
\[
           \Gamma=\{(m_1,m_2,n_1,n_2)\in\Z^4:m_i+5n_i=0,\ i=1,2\}.
\]
The first classes beyond pairs and divisor insertions occur on $X_2^5\times S$. The quotient of its middle Tate space by the invariant part of the span of these geometric insertions has dimension $12{,}500$ over $\F_{32}$ and all its extensions, and $2{,}500$ over $\F_{2^n}$ with $5\nmid n$. With the abelian input of Theorem~\ref{finite}, $\Lambda=\Gamma$ for this pair.
\end{proposition}
\begin{proof}
Three simple poles give genus two by Artin--Schreier ramification. To apply the mixed-characteristic setup in \cite{ls} one can lift the smooth weighted sextic
\[
      W^2+(x^3+x+1)W=(x^2+x+1)(x^3+x+1)
\]
to $\Z_2$ by the same equation, homogenized in weights $1,1,3$. Indeed it avoids the vertex, is smooth over the simple poles and is \'etale over the rest of the base in the special fibre. It is finite flat over the projective line, so properness gives smoothness over $\Z_2$. Its relative Jacobian lifts $B$. The point counts $2,10$ over $\F_2,\F_4$ give the Frobenius polynomial $T^4-T^3+3T^2-2T+4$ on $H^1(B)$. Its Newton polygon gives ordinarity. The Kummer surface $S$ is K3 and its $H^2(1)$ is the twisted exterior square of $H^1(B)$ plus a permutation space of dimension sixteen \cite[\S4.2 and Corollary~4.4]{ls}. The exterior square after twist has polynomial $(T-1)^2 Q(T)/2$, by taking pairwise products and dividing by two.

Write the roots of $Q$ as $\beta_1^{\pm1},\beta_2^{\pm1}$. The two representatives are independent modulo torsion. Indeed $Q$ is irreducible by Proposition~\ref{aniso} and the valuations of the roots above two are $-1,0,0,1$. Thus one prime detects only one reciprocal pair, and transitivity supplies another detecting the other. Over $\F_{32}$ the roots on $T_{X_2}(1)$ are $\beta_j^{\pm1}$ each five times and those on $T_S(1)$ are $\beta_j^{\pm5}$ once each. This proves the lattice and the asserted minimum length. For example the word with five $\beta_1$ and one $\beta_1^{-5}$ cannot be obtained by contracting opposite pairs. For each of four reciprocal choices on $S$, each of the five $X_2$ positions has five choices of a fifth root. Over $\F_{32}$ these give $4\cdot5^5$ independent classes. If $5\nmid n$, their original product with the chosen $S$-label must be exactly one, so four of the five choices are free. The complementary invariant blocks come from pairs and algebraic insertions. This calculation uses rational spans after coefficient extension, with descent by averaging. The rational domination of $S$ by $B$ makes its Chow motive of abelian type, by resolving the map and using pullback and pushforward. Therefore Theorem~\ref{finite} applies to the list.
\end{proof}

\section{A test on the fifth power}\label{sec:degrees}

\subsection{When the Frobenius field forces a fibration}

Let $X$ have finite height over a finite field, for now of arbitrary characteristic. Over a sufficiently large finite extension the transcendental eigenvalues on $H^2(1)$ are the conjugates of a CM number $\alpha$, all with multiplicity $e$. Distinct roots remain distinct on powering. Write
\[
    L=\Q(\alpha),\qquad [L:\Q]=2m,\qquad 2me=22-\rho,\qquad
    d_X=|\det\NS(X_{\bar k_0})|.
\]
Here $\rho$ is geometric. See \cite[Proposition~2.4]{iiks}. We use the discriminant of the trace form for $\disc L$.

\begin{lemma}\label{det}
In $\Q^\times/\Q^{\times2}$ one has
\begin{equation}\label{disc}
                         d_X=(-1)^{me}(\disc L)^e .
\end{equation}
If $\rho=2$ and either $e$ is even or $\disc L$ is square, the geometric divisor lattice is isotropic. If $\rho=2$ or $4$ and $L$ contains an imaginary quadratic field, the same conclusion holds.
\end{lemma}
\begin{proof}
We use a lift preserving the rational divisor space and the action of $L$. To recall its existence, the endomorphism algebra of the transcendental numerical motive is a division algebra with centre $L$, with adjoint acting by conjugation there \cite[Theorem~2.8, Corollaries~2.9 and~3.6]{iiks}. There is a maximal adjoint-stable subfield that is also a maximal subfield. In fact, for a stable commutative field containing $L$ its centralizer is stable. With $0\ne a\in L$ skew-adjoint, every element of the centralizer is a sum of a symmetric element and $a$ times a symmetric element. Unless the field equals its centralizer we can therefore adjoin another symmetric element. Use \cite[Theorem~3.10]{iiks} and pass to a complex realization of the lift.

Write $T$ for the rational transcendental space on this lift. Its determinant is $d_X$ modulo squares, by the orthogonal decomposition of the K3 lattice of determinant $-1$ and the fact that $\rho$ is even. The action on $T$ has adjoint equal to conjugation on $L$. By trace duality the form is
\[
                      (x,y)\longmapsto
                   \Tr_{L/\Q}(\bar x^{\,t}H y)
\]
in an $L$-basis, with $H$ Hermitian. In the determinant, conjugation contributes $(-1)^{me}$, the trace form contributes $(\disc L)^e$ and $\Nm_{L/\Q}(\det H)$ is a square since $\det H\in L^+$. This proves \eqref{disc}. A rational binary form is isotropic exactly when the negative of its determinant is square, giving the first rank-two criteria.

If $K=\Q(\sqrt{-b})\subset L$ with $b>0$, use the same calculation over $K$ to get $d_X=b^{me}$ modulo squares. In rank two $me=10$. In rank four $me=9$, and the divisor form has determinant $-b$. Over a nonarchimedean completion an anisotropic form of dimension four has square determinant, by local classification \cite[Theorems~5.31 and~7.32]{sp}. Thus only places split in $K$ need consideration. At each such place the two idempotents of $K$ are adjoint to one another, giving complementary totally isotropic subspaces of $T$. The ambient K3 lattice is split at every finite place. Indeed it has three hyperbolic planes and two copies of $E_8(-1)$, whose sum has square determinant and Hasse invariant one, as do eight hyperbolic planes there. Witt cancellation gives a split divisor space at the remaining places. The real divisor space is indefinite. Hasse--Minkowski \cite[Theorem~6.1]{sp} finishes the proof.
\end{proof}

\subsection{Signs of the signed permutations}

For one surface write $\Gamma_X$ for $\Gamma$ of Section~\ref{indices}. Galois acts on the $m$ pairs by signed permutations. The sign of its permutation on all $2m$ letters is the product of the $m$ signs, since a swap of whole pairs is even. Thus $\disc L$ is a square precisely when this product is always one. Moreover if the signs for each element are all equal in some choice of representatives, $L$ contains an imaginary quadratic field. Indeed the common sign gives a character trivial on the stabilizer of a chosen root and negative on complex conjugation.

Use Li's symbols for the integral models \cite[\S\S9--11]{li}. We denote the full constant line by $\Z\mathbf{1}$. The following signed-permutation calculation uses only the rational spaces of these models.

\begin{lemma}\label{signs}
The indicated models force the following conditions.
\begin{enumerate}
\item For $m=10$ each of $\Z\mathbf{1},P_5,D_4,\ker_{\Z}B,D_6$ forces $\disc L$ square.
\item For $m=9$ each of $\Z\mathbf{1},T^0_{3,3},R_4,R_5$ forces an imaginary quadratic subfield of $L$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $P$ be the orthogonal projector onto $\Gamma_X\otimes\Q$ for the usual dot product. For a signed permutation $(\pi,\epsilon)$ preserving this space,
\begin{equation}\label{signed}
                      P_{ij}=\epsilon_i\epsilon_j P_{\pi(i)\pi(j)} .
\end{equation}
If all off-diagonal entries are nonzero and $m$ is even, taking the product over $i<j$ gives $\prod_i\epsilon_i=1$. If in addition, or in odd dimension, the absolute value of each off-diagonal entry determines its sign, \eqref{signed} forces all signs equal. We may choose the representatives realizing each model.

For the constant line all entries are $1/m$. Write $J$ for an all-ones matrix of the indicated size. The projector for $P_5$, five repeated pairs with sum of the five values zero, is $(I_5-J_5/5)\otimes(J_2/2)$. For the other three ten-coordinate cases use the unsigned incidence matrix $B$ of the edges of the complete graph on five vertices. We have $BB^t=3I_5+J_5$. The space $D_4$ is the image under $B^t$ of the zero-sum hyperplane, $D_6$ its orthogonal complement. For distinct edges $i,j$ the entry for $D_4$ is
\[
                         \frac{|i\cap j|-4/5}{3},
\]
and the one for $D_6$ is its negative. For $\ker B$, the off-diagonal entry is $-(|i\cap j|-1/2)/3$ by inverting $BB^t$. All are nonzero.

In dimension nine put $P_3=I_3-J_3/3$ just in this paragraph. For the three constant triples with sum of the three values zero the projector is $P_3\otimes(J_3/3)$. The zero-margin grid has projector $P_3\otimes P_3$. The grid with all row and column sums equal adds $J_9/9$ to that projector. In the three cases the off-diagonal values multiplied by nine are respectively $\{2,-1\}$, $\{-2,1\}$ and $\{-1,2\}$. This proves both assertions.
\end{proof}

\subsection{Remaining cases}

\begin{proof}[Proof of Theorem~\ref{five}]
Only the converse needs proof. For an isotropic nonordinary surface apply Theorem~\ref{finite}. For a supersingular surface one can also use the divisor theorem directly. Ordinary surfaces have no relations after separation \cite[Theorem~4.1]{li}. When $\Gamma_X=0$, all invariant words are products of opposite pairs and divisor classes up to permutation. The square theorem supplies these classes.

The only remaining geometric ranks are two and four, by evenness and the existence of a genus-one fibration in rank at least five. Suppose first that $\rho=4$. For $me=9$ the proper half-degrees are $1,3$. At $m=1$ there are no relations, and at $m=3$ a nonzero lattice is the constant line after changing signs \cite[Theorem~11.4]{li}. The latter gives an imaginary quadratic subfield and Lemma~\ref{det} applies. At $m=9$ Lemmas~\ref{det} and~\ref{signs} leave only $T_{3,3}$ among the nonzero models. If $\rho=2$, then $me=10$. Even $e$ is covered by Lemma~\ref{det}, and $m\le2$ has zero lattice. For $m=10$ apply the same two lemmas.

For clarity the surviving possibilities with a nonzero lattice are listed below. The heights and the integral generation bounds are from \cite[Theorem~11.4]{li}. A row need not occur in characteristic two.
\[
\begin{array}{ccccc}
\toprule
\rho&m&\Gamma_X&\text{height}&\text{generator length at most}\\
\midrule
4&9&T_{3,3}&2,4,6&3\\
2&10&T_{5,2}&2,4,8&5\\
2&10&B_5&3,4,5&4\\
2&10&C_5^\pm&4,5&5\\
2&10&Z_5&4,6&3\\
\bottomrule
\end{array}
\]

A test in middle degree on five copies includes the middle-degree tests on fewer copies by padding with ample divisors and contracting with their duals. For each integral generator in the table take a word of its length, with opposite letters prescribed by negative signs. Both this block and its opposite are in the invariant span and hence algebraic at the testing prime. Products of words realize addition before cancellation. For any unwanted opposite pair, choose dual vectors and contract by the cup product. The square theorem supplies arbitrary opposite pairs for insertion. These operations and permutations are algebraic. Thus integral generation gives every invariant tensor, as in \cite[Theorem~3.2]{li}. This includes all degree summands since the remaining slots are provided by divisors, units and points. Perfect pairings between the opposite invariant spaces give nonsingular matrices of rational intersection numbers. By independence of the Frobenius polynomials \cite[Theorem~1]{km} and the same argument as in Theorem~\ref{finite}, this suffices at every prime.
\end{proof}

In particular, using those inputs, all powers are covered in characteristic two at height ten. The calculation makes no joint independence assumption in Theorem~\ref{finite}. Theorem~\ref{five} is a test for a single surface. Relations between surfaces outside Theorem~\ref{finite} can require separate correspondences.

\subsection{One intersection in each surviving case}

The bound can be made more specific. For any of the five remaining rows we need just \emph{one} pair of opposite words, in the length in the last column. This is an integral assertion about the actual Galois group. Transitivity under the full automorphism group of a model would not suffice.

\begin{proposition}\label{one}
In each row of the table, in any characteristic with the indicated $m$ and $\rho$, there is an index $u$ of the indicated length whose Galois orbit generates $\Gamma_X$ over $\Z$. For all-powers Tate it is necessary and sufficient that two cycles projected to the ordered blocks $u,-u$ have nonzero intersection. The two projections can be applied to the same rational cycle. The index can be chosen as follows.
\begin{enumerate}
\item In the two constant-block cases choose one block indicator.
\item For $B_5$ use a vertex cut of the oriented complete graph. For $Z_5$ use an oriented triangle.
\item For $C_5^\pm$ choose the all-ones potential in the parity parametrization below.
\end{enumerate}
\end{proposition}
\begin{proof}
On transitive blocks the orbit of one indicator and its negative contains all signed block indicators. For the two oriented graph cases the unsigned support of the off-diagonal entries of the cut projector records adjacency of edges, as does that of the complementary projector. Indeed for an oriented incidence matrix $C$ the cut projector is $C^t C/5$ since $CC^t=5I-J$. The vertices are recovered as the five cliques of size four. Hence the action is induced by vertex permutations up to a common sign, since adjacency determines relative signs by \eqref{signed}. Edge transitivity implies vertex transitivity and transitivity on three-element sets by taking complements. All cuts at vertices generate the integral cut lattice, by subtracting a common constant from the potentials. Triangles generate the integral cycle lattice, by eliminating the edges outside a star. Complex conjugation supplies global reversal in every case.

For the polygon write the columns of $D$ as $e_i+e_{i+1},e_i-e_{i+1}$ at edge $i$ of a pentagon, with cyclic indices. The kernel $\Gamma_X$ consists of
\[
              a_i=(s_i-s_{i+1})/2,\qquad b_i=(s_i+s_{i+1})/2
\]
for integer potentials of common parity \cite[Lemma~11.1]{li}. We show all $2^5$ possible sign potentials are in one orbit. Write $G$ for the signed action. Every $g\in G$ induces an orthogonal action on the vertex space with $Dg=R_gD$, since $DD^t=4I$. The two columns for an edge are recognizable by their identical sets of nonorthogonal \emph{other} columns. The graph on these pairs is the pentagon, and the intersections of the spans of adjacent pairs recover the vertex lines. Thus $R_g$ acts on the vertices by a dihedral permutation with signs. This representation is faithful since all column lines are distinct.

Its subgroup of diagonal signs contains common reversal and is invariant under a five-cycle. It is either the common signs or all signs, since the augmentation part on five letters is irreducible over $\F_2$ by the order of $2$ modulo $5$. In the first case, after changing vertex signs a lift of order five is an unsigned rotation. Every lift of a reflection conjugates the rotation to its inverse, since the negative of that inverse has order ten. Its signs must therefore all be the same. This would give two orbits on column lines, the sums and the differences in the new vertex signs, contrary to transitivity. So the full diagonal group occurs. A vertex sign change carries a potential $s$ to the corresponding sign change of $s$, as one sees from $a_i+b_i=s_i$ and $a_i-b_i=-s_{i+1}$. All sign potentials have length five in edge coordinates. They generate the parity lattice, since changing one sign gives a difference $2e_i$.

In every row $e=1$. A nonzero intersection of projected cycles on opposite words remains nonzero on every Galois conjugate. Indeed the degrees are computed by applying correspondences with coefficients in the splitting field to rational cycles and taking intersection numbers there. This uses only conjugation of the coefficients. Each word is a line after scalar extension. Integral generation and the contraction argument now give all powers. Conversely full Tate gives the required intersection by perfect pairing. To use a single rational cycle, take the ordered projectors for $u,-u$ with the same underlying slots. The quadratic form obtained by pairing the two projections is nonzero on their direct sum. If cycles span both lines jointly, it is nonzero on some rational linear combination by polynomial density.
\end{proof}

\paragraph{Research disclosure.}
The contributor directed the research and selected the results for submission. OpenAI Codex (GPT-6) generated most of the text and developed the arguments and computations. Separate AI agents reviewed the proof and proposed corrections. No human checking or understanding of any part is claimed. The geometric arguments and the proof for pairs are independent of the higher abelian Tate theorem. The arithmetic applications specify where that input and the classification of relation lattices enter.

\end{document}